\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,array,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hmargin=1.15in,vmargin=1.11in]{geometry}
\usepackage{etoolbox,afterpage}
\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\normalfont\small\authors}{}{\PackageError{author}{The author block could not be set}{}}
\makeatother
\usepackage{refcount}
\usepackage[hidelinks,bookmarksnumbered,bookmarksdepth=3,linktocpage=true]{hyperref}
\hypersetup{pdftitle={Counterexamples to Bonnafe's semicontinuity conjecture},pdfauthor={Yifeng Zhang}}
\allowdisplaybreaks[2]
\newcommand{\roomfor}[1]{\par
 \ifdim\pagetotal<\pagegoal
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip\relax
    \newpage
  \fi
 \fi}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}

\newcommand{\HH}{\mathcal H}

\newcommand{\ba}{\mathbf a}

\newcommand{\spc}{\operatorname{sp}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexa}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\title[One-sided counterexamples]{Counterexamples to Bonnaf\'e's semicontinuity conjecture}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}

\date{}
\subjclass[2020]{Primary 20C08, Secondary 20F55, 16G99}
\keywords{Coxeter groups, Hecke algebras, unequal parameters,
Kazhdan--Lusztig cells, semicontinuity, cell modules}
\begin{document}

\begin{abstract}

Kazhdan--Lusztig cells of a Coxeter group depend on the weights of its simple reflections.
Bonnaf\'e conjectured that incident chamber cells generate the cells on a wall, with additional translations at zero parameters.
We classify one-sided failures through rank three and construct a positive counterexample in rank four, the smallest possible rank.
In this example, P1--P15 hold at positive integral weights and two-sided generation persists on the wall.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}
Kazhdan and Lusztig defined cells from multiplication in the
canonical basis of a Hecke algebra \cite{KL}. In Lusztig's
unequal-parameter theory \cite{LusztigBook}, a weight assigns a
value to each simple reflection, constant on conjugacy classes.
In this paper the variables of these classes are independent.
We study left and right cells of the regular algebra. The
Gelfand $W$-graphs of \cite{MZ} have a different module as input.

Bonnaf\'e \cite[Conjecture~A]{BonSemi} asks for finitely many
rational hyperplanes on whose facets the cell partitions are
constant. A chamber is a facet of full dimension. At a wall the
equivalences from the chambers whose closures contain the wall
should generate the wall equivalence, allowing also translations
by the generators of weight zero. This means taking the smallest
equivalence containing all those relations. Refinement gives
one inclusion. The other requires paths in this union.
Bonnaf\'e and Guilhot \cite{BGasym} obtained refinement results
at a vanishing parameter in the lowest two-sided cell.
Guilhot's affine partitions \cite{Guilhot} and the proofs of
Lusztig's properties by Guilhot and Parkinson \cite{GPC,GPG}
give positive cases in affine root rank two.
In finite type $B$ the description by tableaux
\cite{BI,BGIL} leads to the wall formulas and integral
filtrations in \cite{ZS,ZFinite}.

For infinite groups the zero-weight decomposition
\cite{BonDyer,BonSemi} changes the simple system.
We use the complete graph and triangle theorems
\cite{XiComplete,XieComplete,GaoXie,SeriesVI} to detect a
separation after this change. The rank-three classification
combines \cite[Theorems~6.1 and 8.1]{SeriesVI} with the finite
and affine cases. A direct proof for an infinite bond also
answers the last question of \cite[Remark~5.6]{Guilhot}.
At positive weights, parabolic
induction \cite{GeckInd,GeckRelative} and the finite row of
\cite{SeriesV} give a different separating subset.
The degree and specialization theorems
\cite{SeriesII,SeriesIII,SeriesIV,SeriesVII} let us compare
these obstructions with the other semicontinuity assertions.

Write $m_{ij}$ for the order of the product of simple reflections
$i,j$, using digits for these reflections in words. The Coxeter
rank counts the simple reflections, including those of weight zero.

\begin{theorem}[Main result]\label{th:ixmain}
A Coxeter system of rank at most three admits a weight at which
one-sided generation fails if and only if it has rank three and
its pair exponents form the multiset
\[
 \{r,2r,h\},\qquad r\ge3\text{ odd},\qquad
 h\in\{2,4,6,\ldots\}\cup\{\infty\},\qquad (r,h)\ne(3,2).
\]
It fails on the axis where the generator off the odd edge has
weight zero and the other two weights are positive.

At strictly positive weights the least possible rank is four.
In the system with
\[
 m_{01}=m_{03}=m_{13}=4,\qquad m_{12}=m_{23}=3,\qquad m_{02}=2,
\]
the words $121012$ and $121012\,30\,1313$ belong to one right
cell at equal positive weights. No sequence of incident right
chamber moves joins them. Inversion gives the left obstruction.
Lusztig's properties P1--P15 hold for every positive integral
weight on this system. On the indicated wall the two-sided
generation formula does hold.
\end{theorem}

Section~\ref{sec:pre} states the parabolic and specialization results
used below. Section~\ref{sec:counter} exhibits two elements of one wall
right cell in distinct classes of the incident join, using a prefix
condition in rank three and a right submodule in rank four. Section~\ref{sec:limits} proves the rank bounds, treats a
one-sided preorder and establishes two-sided generation for the
rank-four example.

\section*{Declaration of AI use}
\begingroup\small
\interlinepenalty=10000
During the preparation of this work, OpenAI ChatGPT and Codex were used to assist with literature searches, proof drafting and revision, the development of computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.
\par\endgroup

\section{Preliminary}\label{sec:pre}

\subsection{Weights, cells and their modules}\label{sub:weight}
Let $(W,S)$ be a Coxeter system, with $S$ finite unless a
reflection subgroup is under discussion. Write $m_{st}$ for
the order of $st$, $\ell$ for length, $\le$ for Bruhat order
and $W_K$ for the parabolic subgroup generated by $K\subset S$.
We call $K$ spherical if $W_K$ is finite and then
write $w_K$ for its longest element. The spherical rank
is the largest cardinality of a spherical subset of $S$. A dot
between factors indicates addition of lengths. A prefix, suffix
or factor is understood in a reduced expression, so $u$ is a
factor of $w$ if $w=x\cdot u\cdot y$ for some $x,y$. Write
$\mathcal L(w),\mathcal R(w)$ for its left and right descent
sets, given by the simple reflections decreasing length on the
respective sides. We use the exchange condition, the word property, parabolic
factorization and the following facts
\cite[Chs.~1--2]{BjBr}, \cite[\S1]{BonDyer}. A descent set
generates a finite parabolic, and the longest word of any
subset of the left descents is a prefix. The element $u$ is
shortest in $W_Ku$ precisely if it has no left descent in
$K$. If $u$ has none but $uq$ does for $q\in S$, then
$uq=pu$ for some $p\in K$ and $\ell(uq)=\ell(u)+1$.
We use one more descent observation of Xi
\cite[Lemma~2.2]{XiComplete}. If the three exponents
among distinct $r,s,t$ are at least three, an element
with reduced prefix $rs$ cannot have $t$ as a left
descent. One may take its parabolic prefix on the three
letters before applying the result.

For two further prefix tests use the geometric representation
\cite[\S\S5.3--5.6]{Humphreys}, \cite[\S2.1 and
Proposition~2.1]{HL}. Write $\alpha_s$ for its simple roots
of norm one, with $(\alpha_s,\alpha_t)=-c_{st}$ for $s\ne t$,
where $c_{st}=\cos(\pi/m_{st})$ and $c_{st}=1$ for infinite
exponent. The action is $s(\beta)=\beta-2(\beta,\alpha_s)\alpha_s$.
For any reduced expression $s_1\cdots s_k$ of $x$ the roots
$s_1\cdots s_{j-1}(\alpha_{s_j})$ form its inversion set $\operatorname{Inv}(x)$,
the positive roots taken to negative roots by $x^{-1}$.
For a positive root $\beta$ with reflection $s_\beta$,
$\ell(s_\beta x)>\ell(x)$ exactly when $x^{-1}\beta$
is positive, by the inversion criterion
\cite[\S5.7]{Humphreys}. We also use the finiteness
criterion in \cite[\S6.4]{Humphreys}. The standard
form is positive definite exactly in finite type.
In a triangle with one exponent two and the others
$m,k$ this means $1/m+1/k>1/2$, by the determinant.
Two roots in one inversion set have inner product greater than $-1$.
Indeed if their inner product is at most $-1$, their
nonnegative span contains infinitely many positive roots of
their dihedral subsystem \cite[\S1.3 and Example~2.1]{HLR}.
All would be inversions. In particular a prefix $rs$
excludes descent $t$ if $c_{st}+2c_{rs}c_{rt}\ge1$, by
pairing $r(\alpha_s)$ with $\alpha_t$. This includes Xi's
observation.

Let $\bar S$ be the set of $W$-conjugacy classes in $S$.
They are the components obtained by joining pairs with finite
odd exponent. Put $\Lambda=\Z[\bar S]$ as a free abelian
group, with basis elements $\bar s$. A weight $L$ is a
homomorphism from $\Lambda$ into a totally ordered abelian
group. Write $L(s)=L(\bar s)$ and extend to $W$ by adding
along a reduced word. Replace the target by the image
$\Gamma_L$ without changing the cells
\cite[Proposition~2.2]{BonSemi}. An integral weight takes
values in $\Z$. Positive and nonnegative refer to the values
on $S$, and the zero set is $\{s:L(s)=0\}$.

Put $A_L=\Z[\Gamma_L]$, now the group ring with monomials
$v^g$. The Hecke algebra $\HH_L$ has standard basis $T_w$,
length-additive products $T_xT_y=T_{xy}$, and
$T_s^2=1+(v^{L(s)}-v^{-L(s)})T_s$. The bar involution sends
$v^g$ to $v^{-g}$ and $T_w$ to $T_{w^{-1}}^{-1}$.
Use the bar-fixed basis
\[
       C_w=T_w+\sum_{y<w}p_{y,w}T_y,\qquad
       p_{y,w}\in\bigoplus_{g<0}\Z v^g,\qquad
       C_x C_y=\sum_z h_{x,y,z} C_z .
\]
This is the negative-power convention of
\cite[\S\S3--6]{LusztigBook}, \cite[\S1]{BonSemi}.
The $A_L$-linear anti-involution $*$ inverts indices of
either basis. The standard trace $\tau(T_w)=\delta_{w,1}$
satisfies $\tau(T_xT_y)=\delta_{x,y^{-1}}$.
Superscripts or subscripts specify the weight when necessary.

The left preorder $\leq_L$ is generated by $z\leq_L y$
if $h_{x,y,z}\ne0$ for some $x$. The subscript here denotes
the side. Use $\leq_R$ for right multiplication and
$\leq_{LR}$ for the preorder generated by both. One may
use simple generators, since they generate the algebra.
Mutual reachability defines the left, right and two-sided
cells. Write $\sim_\bullet^X$ for the equivalence at weight
$X$, with $\bullet=L,R,LR$. A lower set contains all
predecessors of its members. Its span is an ideal on the
chosen side. For a cell $E$ the module $V_E^X$ is the
quotient of its weak lower span by its strict lower span.
It has basis indexed by $E$. A two-sided section carries
two actions and an internal multiplication. Augmentation
$v^g\mapsto1$ gives the group ring $\Z W$ and the integral
module $\widehat V_E^X$. See \cite[\S8]{LusztigBook} and
\cite[\S2]{BonSemi}.

Leading words give $x\cdot y\le_R x$ and $x\cdot y\le_L y$.
Suppose $L$ is positive. We recall the right cover formula
\cite[(2.2)]{SeriesII}. For $ys<y<w<ws$ with
$\ell(w)=\ell(y)+1$, put $c=L(w)-L(y)$. Then
\begin{equation}\label{eq:covercoef}
 [C_y](C_w C_s)=
 \begin{cases}
  0& L(s)<c,\\
  1& L(s)=c,\\
  v^{L(s)-c}+v^{c-L(s)}& L(s)>c .
 \end{cases}
\end{equation}
The left version follows by inversion.
For a simple reflection $s$ we have
$C_s=T_s+v^{-L(s)}$ at positive weights, and for $sx<x$
one has $C_sC_x=(v^{L(s)}+v^{-L(s)})C_x$
\cite[\S6]{LusztigBook}. In particular the canonical
vectors with right descent $s$ span a left ideal. The
analogous assertion holds for left descents in right ideals.
At positive weights the right descent set is constant on a left cell
\cite[\S8.6]{LusztigBook}. Changing signs on any set of
weight classes gives an isomorphism $T'_s\mapsto\epsilon_s T_s$,
where $\epsilon_s=-1$ on the changed classes and $1$ elsewhere.
It takes $C'_w$ to $\epsilon_w C_w$ for the resulting sign
character and commutes with $*$. Thus the preorders are
unchanged, and one twists each external action accordingly
\cite[Proposition~2.4 and Corollary~2.5]{BonSemi}.

\subsection{Arrangements and specialization}\label{sub:arr}
A finite rational arrangement is given by nonzero forms
$\lambda\in\Lambda$, up to proportionality, and is
\emph{complete} if it includes the coordinate forms.
A facet prescribes all their signs. A chamber has no zero
signs. A facet $F$ is incident to a facet $F'$ on its
boundary side, written $F\subseteq\overline{F'}$, if the
signs on $F$ are obtained from those on $F'$ by allowing
some signs to become zero. For a complete arrangement the set
$I_F=\{s\in S:X(s)=0\}$ is independent of $X\in F$.
Put $W_F=\langle I_F\rangle$. Write $\operatorname{tr}^{F}_\bullet$
for the translation equivalence of $W_F$ on the left, right
or both sides. The join $\vee$ of equivalences is the
equivalence generated by their union.

We use the ordered-weight form of Bonnaf\'e's conjectures
\cite[\S\S3.B--3.E, 4]{BonSemi}. Conjecture~A asks for a
finite complete arrangement satisfying the following for
each side.
\begin{enumerate}
\item[(a)] The partition is fixed on every facet $F$, defining
$\sim_\bullet^F$.
\item[(b)] With $C$ ranging over the incident chambers one has
\begin{equation}\label{eq:join}
          {\sim_\bullet^F}
          =\operatorname{tr}^{F}_\bullet\ \vee\
                 \bigvee_{F\subseteq\overline C}{\sim_\bullet^C}.
\end{equation}
\end{enumerate}
The inclusion from right to left in~\eqref{eq:join} is
called refinement here. The converse is generation.
When A holds, the smallest such arrangement is the essential
arrangement \cite[Proposition~3.11]{BonSemi}. Conjecture~B
uses this arrangement. Fix a cell $E$ on $F$ and a weight
in one incident chamber. The chamber cells in $E$ are to be
grouped in finitely many blocks with smaller cells placed in
the same or earlier blocks. The integral module of $E$ should
have a filtration whose sections are the direct sums of the
chamber modules in these blocks. A positive-domain statement
uses only strictly positive weights, so the translations in
\eqref{eq:join} are trivial.

\begin{lemma}[Finite sign tests {\cite[Lemma~2.1]{SeriesII}}]\label{lem:sign}
The signs of finitely many lattice elements at an ordered
weight are realized by an integral weight. At bounded
input lengths the canonical columns, the inverses of the
transition matrices, the products and all comparisons
between their exponents are determined by a finite list
of such tests.
\end{lemma}

The sign realization is also \cite[Lemma~2.2]{ZS}.
The extension to products follows by triangularity as
in \cite[Lemma~2.2]{ZFinite}.

A weak specialization $Y\to X$ is a homomorphism
$\psi:\Gamma_Y\to\Gamma_X$ preserving nonnegativity with
$\psi Y=X$. Extension along $v^g\mapsto v^{\psi g}$,
denoted by $\spc$, identifies the standard bases. One has
\begin{equation}\label{eq:trans}
       \spc(C_w^Y)=C_w^X+\sum_{z<w}n_{zw}C_z^X,\qquad
                              n_{zw}\in\Z .
\end{equation}
Indeed both triangular changes have nonpositive exponents,
and bar invariance of the resulting entries forces exponent
zero. See \cite[Lemma~5.1]{ZS}, \cite[Lemma~2.1]{ZFinite}
and \cite[(2.1)]{ZAffine} for this comparison, also in the
dagger convention. The lexicographic lift $(X,Y)$ has
$X$ as first coordinate and specializes weakly to $X$.
For $X\ge0$ call $Y$ an \emph{injective refinement}
if $Y$ is strictly positive, injective on $\Lambda$ and
admits a weak specialization to $X$. On any complete
arrangement with constant partitions, the join in
\eqref{eq:join} can equivalently use all injective
refinements and the same translations
\cite[\S4, Proposition~4.6]{SeriesVI}. Indeed a positive
incident chamber is represented by following $X$ with an
injective chamber weight in lexicographic order. Sign changes
on zero coordinates account for the other chambers, after
including sign images in the arrangement.

\subsection{Values and comparison}\label{sub:properties}
For a nonzero element of $A_L$ its degree is the largest exponent.
Write $\deg0=-\infty$, use $[v^e]$ for extraction of one
coefficient and take the maximum over the coordinates of a
vector when computing its degree. Put
\[
 \ba_L(z)=\max_{x,y}\deg h_{x,y,z}
\]
when the maximum exists. For positive integral weights in
finite rank boundedness follows from \cite{CHbound}.
We refer to the fifteen properties of the canonical basis
in \cite[\S14.2]{LusztigBook} as P1--P15.
The comparison properties used here say that $\ba$ weakly
increases down the two-sided preorder (P4), that comparison
at equal value gives equivalence on the given side (P9--P11),
and that the value on a standard parabolic is the intrinsic
one (P12). In particular a length-additive extension cannot
lower the value.

For finite rank and spherical rank at most three, P1--P15
hold at every positive integral weight
\cite[Theorem~8.30]{SeriesVII}. At all nonnegative ordered
weights in this class the value exists, the comparison
properties hold and there is a finite complete arrangement
with constant partitions and refinement. For a lexicographic
lift of such a weight the projection onto the primary
coordinate takes the value of each word to its old value
\cite[Theorems~4.5 and~4.7]{SeriesII}. This uses the two
orders on the infinitesimal part, with signs allowed at
zero parameters. We use the integral filtration for
incident facets from \cite[Theorem~6.3]{SeriesIV}
under the integral hypotheses supplied by
\cite[Theorem~8.30]{SeriesVII}. Existence of the arrangement
uses the hypotheses of \cite[Corollary~5.7]{SeriesIII}
on every zero set, including the boundary.

\subsection{Zero weights}\label{sub:zero}
Suppose $L$ vanishes exactly on $I$ and is positive elsewhere.
Let $G=W_I$,
$\widetilde S=\{gsg^{-1}:g\in G,\ s\in S\setminus I\}$ and
$\widetilde W=\langle\widetilde S\rangle$. By
\cite[Theorems~1.1, 1.8 and Corollaries~1.3--1.4]{BonDyer},
$(\widetilde W,\widetilde S)$ is a Coxeter system and
$W=\widetilde W\rtimes G$. Its weight at $gsg^{-1}$ is
$L(s)$. In $w=xg$ with $x\in\widetilde W$ and $g\in G$,
$\widetilde\ell(x)$ counts the letters outside $I$ in any
reduced expression of $w$. We recall the matrix rule. For
$gsg^{-1},hth^{-1}$ use a shortest representative $v$ of
\[
  W_{I\cap s^\perp}g^{-1}h W_{I\cap t^\perp},\qquad
    s^\perp=\{q\in S:m_{qs}=2\}.
\]
For $s\ne t$ the exponent is $m_{st}$ if $v=1$ and $\infty$
otherwise. For $s=t$ the generators agree if $v=1$.
Otherwise the exponent is $m_{su}/2$ if $v=u\in I$ and
$\infty$ if $\ell(v)>1$, with $\infty/2=\infty$.

Bonnaf\'e \cite[Proposition~2.10 and Corollary~2.13]{BonSemi}
identifies the Hecke algebra with the corresponding crossed
product. For $x,y\in\widetilde W$ and $g,h\in G$ one has
\begin{equation}\label{eq:zero}
 C_{xg}=\widetilde C_x T_g,\qquad
 C_{xg} C_{yh}=\sum_z\widetilde h_{x,gyg^{-1},z} C_{zgh}.
\end{equation}
The left, right and two-sided cells are respectively
$G\widetilde D$, $\widetilde D G$ and $G\widetilde D G$,
taking a cell $\widetilde D$ on the corresponding side.

\subsection{Induction from a standard parabolic}\label{sub:parind}

Let $K\subseteq S$. Write $W^K$ for the shortest
representatives of the cosets $wW_K$, and $\HH_K$ for the
Hecke algebra of $W_K$ over the ambient coefficient ring.
The canonical basis restricts to $\HH_K$. We use Geck's parabolic
induction theorem \cite{GeckInd},
\cite[Proposition~3.2, Corollary~3.5 and
Theorem~3.6]{GeckRelative}. For a left cell $D$ in $W_K$
the induced module $\HH_L\otimes_{\HH_K}V_D^L$ is a
subquotient of the regular module with canonical basis
indexed by $xb$, $x\in W^K$, $b\in D$. In this quotient,
for $\bar C_b$ the class of $C_b$ in $V_D^L$, one has
\begin{equation}\label{eq:induce}
 T_x\otimes\bar C_b
 =\bar C_{xb}+\sum_{\substack{y\in W^K,\ \ell(y)<\ell(x)\\c\in D}}
            a_{yc}\bar C_{yc},\qquad \deg a_{yc}<0 .
\end{equation}

The zero-weight extension is
\cite[\S2.7, (2.8)]{SeriesII}. In particular the
parabolic equivalences lift by induction, the one-sided
partitions restrict by intersection, and the parabolic prefix map
$\pi_K(w)$, with $\pi_K(w)^{-1}w$ shortest modulo $W_K$
on the left, preserves the right preorder. Invert to
obtain the suffix map $\rho_K$ and the left preorder.
For spherical $K$ at positive weights,
$C_{w_K}=\sum_{y\in W_K}v^{L(y)-L(w_K)}T_y$, and
$C_{w_K}\HH_L$ has canonical basis indexed by words
starting with $w_K$ \cite[\S\S8,12]{LusztigBook}.

\subsection{Finite parabolics and affine Weyl groups}\label{sub:affinput}

For the finite groups used below the positive integral
properties follow from \cite[\S15]{LusztigBook}, \cite{EW},
\cite[Propositions~5.1--5.2]{Giso} and
\cite[Theorem~4.1]{TangP}. For $B_3$ see also
\cite[\S25.1.A]{BonBook} and \cite[Lemma~5.23]{SeriesVII}.
For an irreducible finite factor with two weight classes
write $a,b$ for the simple values. The positive essential
walls in $B_n$ are $b=ja$ for $1\le j<n$, with $b$ the
end parameter \cite[Theorem~4.9]{ZS}. In $F_4$ they are
$b=a$, $b=2a$ and $a=2b$ \cite[Theorem~5.4]{BonSemi}.
In $I_2(2k)$ only $b=a$ occurs
\cite[Proposition~5.1]{BonSemi}, in agreement with $B_2$.
A one-class factor has no positive wall. The full
arrangements include the coordinates and all sign images.

The finite partition and integral conclusions A and B are
assembled in \cite[Table~1 and Corollary~4.4]{ZFinite}.
Left cells restrict to left cells by nonempty intersection
with a standard parabolic
\cite{GeckInd,GeckRelative}, \cite[Remark~3.13]{BonSemi}.

For $\widetilde C_2$ and $\widetilde G_2$ we use the proofs
of P1--P15 in \cite{GPC,GPG} and the partitions of
\cite[Theorems~5.2 and~5.4]{Guilhot}. For equal positive
weights we use \cite[\S15]{LusztigBook} with \cite{EW,CHbound}.
The transition to ordered weights for the two unequal affine
systems of root rank two is also given in \cite[\S6]{ZAffine}.

We spell out the connected-component formulation of
\cite[Conjecture~3.3 and Remark~5.6]{Guilhot}, including
its proposed extension to infinite Coxeter groups. At positive
integral weights let
\begin{equation}\label{eq:Gmax}
 m_L(w)=\max\{\ba_{L|_K}(d):d\in W_K,\ W_K\text{ finite},
                             \ d\text{ a factor of }w\}.
\end{equation}
The two-sided cells should be the connected components
of its fibres under left and right simple steps, and the
left cells the components under left steps alone. For
$\widetilde C_2$ and $\widetilde G_2$ this is
\cite[Theorems~5.1 and 5.3]{Guilhot}. For a complete graph, meaning that all distinct generators
have exponent at least three, the value at a positive
integral weight equals \eqref{eq:Gmax}. The right cells are
the components of the right simple steps of constant value.
Each value gives one two-sided cell
\cite[Theorems~6.13, 7.3, 8.2 and Corollary~8.3]{XieComplete},
\cite[Proposition~2.2]{SeriesII}.
The identification of two-sided cells with levels holds at
all nonnegative ordered weights for these graphs
\cite[Theorem~6.1]{SeriesVI}.
In computing the maximum one needs only the spherical longest
factors, with value their weight, and one further word for
each finite even exponent $m_{st}=2k\ge4$ with $L(s)>L(t)$.
It is the alternating word of length $2k-1$ starting with $s$
and has value $kL(s)-(k-1)L(t)$
\cite[\S13.11]{LusztigBook} at positive integral weights.
For arbitrary nonnegative ordered weights, including
$L(t)=0$, use \cite[\S2.6 and Theorem~4.1]{SeriesVI}
in the dihedral parabolic.

We also use the following length property. When $K=\{s,t\}$
is spherical of exponent at least three, $x$ has no right
descent in $K$ and $y$ no left descent in $K$, the product
$xw_Ky$ is length-additive in a complete graph
\cite[Lemma~2.5]{XiComplete}, \cite[Lemma~5.3(i)]{XieComplete}.

If every spherical triple of a finite-rank system is
irreducible, then $\ba_L=m_L$ for every nonnegative ordered
weight. One also has constant partitions on facets, refinement
and the integral filtrations. At positive integral weights
all fifteen properties hold \cite[Theorem~3.20]{SeriesVII}.
At a positive weight all spherical longest elements of maximal
weight belong to the same lowest two-sided cell
\cite[Theorem~5.7]{SeriesII}. These facts will be used together
in Section~\ref{sec:limits}.

\subsection{One-sided joins in rank three}\label{sub:prior}
The classification uses two results on Coxeter systems of
spherical rank at most two. In a system with no commuting pair admitting
a common third generator at finite exponents from both,
\cite[Theorem~6.1]{SeriesVI} gives two-sided generation. One-sided
generation at a zero set $I$ fails precisely if there are
$i\in I$ and $s,p,q\notin I$ with
\[
 p\ne q,\qquad \bar s=\bar p=\bar q,\qquad
 m_{si}=2k,\quad m_{pq}=k,\quad k\ge2 .
\]
Here $s$ may be one of $p,q$. For a triangle with exponents
$2,m,n$ with $m,n\ge3$ finite and $1/m+1/n<1/2$,
\cite[Theorem~8.1]{SeriesVI} gives two-sided generation. The only
one-sided exception, after interchanging the ends, is
$(m,n)=(2k,k)$ with odd $k\ge5$, at weight zero on the
generator off the odd edge and positive on that edge.
In both results the arrangements give constancy and refinement,
and Conjecture~B holds whenever A holds. For products one takes
the product arrangement and the joins componentwise.

\subsection{The finite row in type \texorpdfstring{$B_3$}{B3}}\label{sub:ixrow}
Use the path $0,1,2$ with exponents $4,3$. As signed
permutations on three entries the generators act on the
right by negating the first entry, interchanging the first
two and interchanging the last two, respectively.
Write $a=L(1)=L(2)$, $b=L(0)$ and assume $0<b<2a$.
Put $A=v^a$, $B=v^b$, $D=A/B+B/A$ and $F=A^2/B+B/A^2$.
We record precisely the part of \cite[Lemma~3.15 and its proof]{SeriesV}
that we need. For $K=\{0,1,2\}$ and $J=\{1,2\}$ the shortest
representatives for $W_J\backslash W_K$ are
\[
 (x_0,\ldots,x_7)=(\varnothing,0,01,010,012,0102,01021,010210)
\]
where the first word is empty. Write $u=w_Jx_4=121012$.
In the right cell module $M$ of $u$ write $m_l$ for the
image of $C_{w_Jx_l}$ whenever the index lies in that cell.
For $b<a$, $b=a$, $a<b$ these indices are respectively
$\{3,4,5\}$, $\{3,4,5,6\}$ and $\{4\}$. Set $m=m_4$,
and write $C_{(j)}$ for a simple canonical generator.
The needed actions are
\[
 mT_1=mT_2=A m,\qquad
 m C_{(0)}=
 \begin{cases}m_5&b\le a,\\ 0&b>a.\end{cases}
\]
For $b\le a$ we have $m_3T_0=B m_3$,
$m_3 C_{(2)}=m_5$, $m_5T_2=A m_5$ and
\[
 m_5 C_{(1)}=
 \begin{cases}
 m_3+D m&b<a,\\
 m_3+m+m_6&b=a .
 \end{cases}
\]
At equality interchanging $m_4,m_6$ preserves the actions.
The row estimates are
\[
 \rho:=\max_{k\in W_K}\deg(mT_k)=4a-|b-a|,\qquad
 [v^{4a}](mT_u)=m_6\quad(b=a).
\]
The degrees for the rows of $m_3,m_6$, whenever present,
are at most $4a$. These finite estimates place no restriction
on the generators outside the triple.

\section{Counterexamples in the least possible ranks}\label{sec:counter}

\subsection{A coordinate wall in rank three}\label{sub:coordthree}

Fix an odd integer $r\ge3$. Let $W$ have simple reflections
$s,t,z$ and exponents
\[
           m_{st}=r,\qquad m_{sz}=2r,\qquad m_{tz}=\infty .
\]
There are two conjugacy classes of simple reflections. Write
$X(s)=X(t)=1$ and $X(z)=0$, and put $I=\{z\}$, $K=\{s,t\}$.
Write $[a,b]_j$ for the alternating word of length $j$ starting
with $a$. Set
\begin{equation}\label{eq:cone}
 x=(sz)^{r-1},\quad d=xs,\quad w=xw_K=d[t,s]_{r-1},
 \qquad \mathcal P=\{wu:\ell(wu)=\ell(w)+\ell(u)\}.
\end{equation}
The two displayed expressions of $w$ obtained by alternating the
initial letter of $w_K$ are all its reduced expressions. Indeed
the final braid is the only possible braid in either expression,
and neither admits a cancellation. In particular $d\notin\mathcal P$.

\begin{theorem}\label{th:counter}
For $X$ as above, $w\sim_R^X d$. The set $\mathcal P$ is stable
under right translation by $W_I$. For every integral weight $Y$
with $0<|Y(z)|<Y(s)=Y(t)$, it is a union of right $Y$-cells.
Consequently no finite complete rational arrangement satisfies
Bonnaf\'e's Conjecture~A for $W$. Both one-sided versions of
part~{\rm(b)} fail.
\end{theorem}

\begin{proof}[The wall equivalence in Theorem~\ref{th:counter}]
The system of Section~\ref{sub:zero} on the wall has generators
$s,t,s'=zsz,t'=ztz$. Its finite off-diagonal exponents are
\[
       m_{st}=m_{ss'}=m_{s't'}=r .
\]
All its weights are one. Figure~\ref{fig:fold} records the two
matrices. As $r-1$ is even, both elements of~\eqref{eq:cone}
belong to $\widetilde W$, and their reduced expressions there
are
\[
           d=[s,s']_r,\qquad
           w=[s,s']_r[t,s]_{r-1}.
\]
Reducedness follows also by counting the letters outside $I$.
Each word contains a longest finite dihedral factor of length
$r$, and none can have higher value in this system. By the
complete graph formula in Section~\ref{sub:affinput}, both
have value $r$. Since $d$ is a prefix of $w$, they are in the
same right cell of $\widetilde W$, hence in the same right
$X$-cell of $W$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={font=\small},scale=.97]
\draw (0,0) node[left]{$t$} -- node[above]{$r$} (1.65,0)
node[above right]{$s$} -- node[right]{$2r$} (1.65,-1.14)
node[below]{$z$};
\foreach \x/\y in {0/0,1.65/0,1.65/-1.14}
  \fill (\x,\y) circle (1.7pt);
\draw[->] (2.65,-.57) -- node[above]{$X(z)=0$} (4.5,-.57);
\draw (5.2,-.57) node[below]{$t$} -- node[above]{$r$}
(6.53,-.57) node[below]{$s$} -- node[above]{$r$}
(7.86,-.57) node[below]{$s'$} -- node[above]{$r$}
(9.19,-.57) node[below]{$t'$};
\foreach \x in {5.2,6.53,7.86,9.19}
  \fill (\x,-.57) circle (1.7pt);
\end{tikzpicture}
\caption{Finite off-diagonal entries of the two Coxeter matrices.
Every omitted pair has exponent $\infty$.}\label{fig:fold}
\end{figure}

We describe all edges leaving $\mathcal P$ in the right Cayley
graph. This also controls paths that travel arbitrarily far
from $w$.

\begin{lemma}\label{lem:exit}
Put $A=[z,s]_{2r-1}$ and $B=[t,s]_{r-1}$. If $wu\in\mathcal P$
and $wuq\notin\mathcal P$ for $q\in S$, then
$uq=pu$ for some $p\in K$. If $u=1$ then $p=q\in K$.
Otherwise $p=s$ and $(u,q)$ is either $(A,s)$ or $(AB,t)$.
\end{lemma}
\begin{proof}
The element $u$ is a shortest representative of $W_K u$ since
both $s,t$ are right descents of $w$. Conversely every such $u$
gives a length-additive $xw_Ku$, by
\cite[Lemma~2.5]{XiComplete} since $x$ has just the right descent
$z$ and $\ell(w_K)\ge3$. Thus $uq$ is no longer a shortest
representative. The parabolic coset lemma gives
$uq=pu$ with $p\in K$ and $\ell(pu)=\ell(u)+1$.

Suppose $u\ne1$. It starts with $z$, so $p,z$ are both left
descents of $pu$. This forces $p=s$, as $\{t,z\}$ generates
an infinite group. The longest prefix $w_{\{s,z\}}=sA=As$
gives $u=A u'$ length-additively and $su'=u'q$, still an
ascent. If $u'$ is nonempty it cannot start with $z$ by
reducedness, or with $s$ because $As$ has a reduced expression
starting with $s$. Thus it starts with $t$. Applying the same
argument to $su'$ gives $u'=B u''$ length-additively, since
$w_K=sB=Bt$, and $tu''=u''q$ is an ascent. A nonempty $u''$
cannot start with $s$, the last letter of $B$. It cannot start
with $t$, since $Bt$ would allow $u'$ to start with $s$.
Finally $z$ is impossible since $t,z$ cannot both be left
descents of $tu''$. This proves the assertion.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:counter}]
No exit is labelled $z$. For the assertion about
chambers, sign change allows us to put $a=Y(s)=Y(t)>b=Y(z)>0$.
Every element in $\mathcal P$ has value at least $ra$, owing
to the factor $w_K$. On the other side of every exit edge
the value is strictly less than $ra$. Indeed the expressions
\[
   x[s,t]_{r-1},\qquad x[t,s]_{r-1},\qquad
   x[s,t]_{r-1}A,\qquad x[s,t]_{r-1}AB
\]
admit neither a braid move nor a cancellation. At the join
before $A$ the adjacent letters are $t,z$. Among the active dihedral factors the only possible one is $[s,z]_{2r-1}$, with
value $ra-(r-1)b$. Thus no edge of constant value leaves
$\mathcal P$. Right cells at these weights are connected by such edges by \cite[Proposition~2.2]{SeriesII}.

For any proposed finite complete arrangement, take the facet
of $X$. Every incident chamber has an integral representative
with $0<|Y(z)|<Y(s)$. Indeed all tested forms nonzero at $X$
keep their signs for small perturbations, and the remaining
nonzero forms are multiples of the $z$-coordinate. One can
therefore take $(Y(s),Y(z))=(N,\pm1)$ for $N$ large. If
part~{\rm(a)} holds, $\mathcal P$ is a union of cells of
every incident chamber. It is also stable under the prescribed
translations. The generated relation separates $w$ and $d$,
contrary to their wall equivalence. Inversion proves the
left-handed assertion.
\end{proof}

\begin{corollary}\label{cor:guilhot}
The implication in the last question of
\cite[Remark~5.6]{Guilhot} for arbitrary infinite groups
is false. Even if all finite standard parabolics satisfy
P1--P15 at positive weights and satisfy semicontinuity,
and the cells of the group are given by the components
of~\eqref{eq:Gmax} at all positive integral weights,
the integral hyperplane assertion of
\cite[Conjecture~4.3]{Guilhot} can fail.
\end{corollary}
\begin{proof}
In Theorem~\ref{th:counter} the finite standard parabolics
have rank at most two. They have the stated properties by
Section~\ref{sub:affinput}. At positive integral weights the dihedral
calculation identifies the maximum in~\eqref{eq:Gmax}
with the one in \cite[(2.7)]{SeriesII}.
By \cite[Proposition~2.2]{SeriesII}, the one-sided cells
are the one-sided connected
components of its fibres. On a two-sided equivalence
path the value is constant by P4. By P9 and P10 every arrow on
the path is a one-sided equivalence. Taking the join
therefore gives the required two-sided components.
Finally the separation in Theorem~\ref{th:counter} uses
only integral points of the incident chambers. It therefore
contradicts the proposed conclusion already over the integers.
\end{proof}

\begin{example}\label{ex:three}
For $r=3$ the two elements are $szszs$ and $szszsts$.
The two shortest exterior neighbours are $szszst$ and
$szszts$. Their values at $(a,b)$ are $3a-2b$ and $a$,
respectively. Even the two exits with nonempty tails in
Lemma~\ref{lem:exit} lead to value $3a-2b$.
At $b=0$ the first five letters become the entire
dihedral longest word $ss's$ in $\widetilde W$.
\end{example}

\subsection{A strictly positive wall in rank four}\label{sub:four}

A different obstruction occurs even when the wall weight
is constant and strictly positive. We prove it directly in
an induced right module. The only cell calculation we import is the finite row in Section~\ref{sub:ixrow}.

Use digits for simple reflections and concatenate them for
words, writing $\varnothing$ for the empty word. Suppose
four generators have the following exponents, with
$\{i,j\}=\{1,2\}$.
\begin{equation}\label{eq:fourdiagram}
\begin{gathered}
 m_{01}=4,\qquad m_{02}=2,\qquad m_{12}=3,\\
 m_{03}\ge4,\qquad m_{i3}=4,\qquad m_{j3}\ge3 .
\end{gathered}
\end{equation}
The two inequalities allow infinite exponents. Put
\[
 K=\{0,1,2\},\qquad P=\{i,3\},\qquad
 u=121012,\qquad p=30,\qquad w_P=i3i3.
\]
Here $W_K$ has type $B_3$ and $u=[2,1,-3]$ in the
notation of Section~\ref{sub:ixrow}. At a strictly positive
weight write $b=L(0)$ and impose
$L(1)=L(2)=L(3)=a$. Define
\[
    \mathcal U=\{u p x:w_P\text{ is a prefix of }x\in W\}.
\]

\begin{theorem}[Strictly positive obstruction]\label{th:four}
In any Coxeter system containing~\eqref{eq:fourdiagram}
the following hold, with arbitrary positive weights on
the other generators compatible with the given values.
\begin{enumerate}
\item All the displayed products in $\mathcal U$ are
length-additive. If $0<b<2a$ and $b\ne a$, the set
$\mathcal U$ is a union of right cells.
\item If $b=a$, then $u\sim_R u p w_P$.
\end{enumerate}
Suppose in addition that $1,2,3$ are conjugate in $W$
and $0$ is not conjugate to them. At every such strictly
positive weight with $b=a$ the two one-sided generation
equalities fail for every finite arrangement satisfying
{\rm(a)}. In particular this holds in rank four for each
even or infinite $m_{03}\ge4$ and odd finite $m_{j3}\ge3$.
\end{theorem}

\begin{example}\label{ex:leastfour}
Take $i=1$, $m_{03}=4$ and $m_{23}=3$. The four generators then have
the following Coxeter diagram.
\begin{center}
\begin{tikzpicture}[scale=.88,every node/.style={font=\small}]
\coordinate (a) at (0,1.65);
\coordinate (b) at (2.25,1.65);
\coordinate (c) at (2.25,0);
\coordinate (d) at (0,0);
\draw (a)--node[above]{$4$}(b)--node[right]{$3$}(c)
 --node[below]{$3$}(d)--node[left]{$4$}(a);
\draw (b)--node[above left]{$4$}(d);
\foreach \i/\j/\k in {a/0/above left,b/1/above right,
 c/2/below right,d/3/below left}
 \fill (\i) circle (1.8pt) node[\k] {$\j$};
\end{tikzpicture}
\end{center}
The words $121012$ and $121012\,30\,1313$ lie in a
single right cell at the constant weight one. The first
lies outside $\mathcal U$ and the second inside it.
Invariance of $\mathcal U$ throughout $0<b<2a$, $b\ne a$,
therefore separates them under every sequence of chamber moves.
This system is irreducible and every
two-generator standard parabolic is finite. The subgroup
on $\{0,1,3\}$ is infinite, with all three exponents four.
\end{example}

\subsection{The separating right submodule}\label{sub:fourcone}

Throughout the proof take $0<b<2a$, including the wall $b=a$.
Use the module, basis vectors, scalar monomials and bound $\rho$
of Section~\ref{sub:ixrow}.

We use the right-handed version of~\eqref{eq:induce} for
\[
                   N=M\otimes_{\HH_K}\HH_L .
\]
We omit the tensor sign, and take degrees in its basis
$m_l T_y$ for $y$ shortest in $W_Ky$. The corresponding
canonical vectors are denoted by $\widehat C_{w_Jx_l y}$.
They differ from these basis vectors by coefficients of
strictly negative degree. For any $x\in W$ the degree of
$m_l T_x$ is therefore computed by applying just the
initial parabolic factor in $W_K$ to $m_l$ and using the
remaining representative as basis index.

Here are the prefix tests that will control the entire
induced module. A word begins with a given sequence if
some reduced expression has this prefix. Stripping a left
descent preserves any other left descent, by the longest
dihedral prefix.

\begin{lemma}\label{lem:fourprefix}
Under~\eqref{eq:fourdiagram} one has the following.
\begin{enumerate}
\item A word beginning with $3i$ has no left descent
in $K$ other than possibly $i$. A word beginning with
$i3i$ does not have descent $0$. The two prefixes $i3$
and $03$ cannot occur for the same element.
\item If $3\in\mathcal L(y)$ then the parabolic prefix
of $y$ on $K$ is one of
$\varnothing,0,1,2,02$.
If $i=2$, the last possibility is excluded.
\item The product $30v$ is reduced and shortest modulo
$W_K$ on the left for every $v\in W_P$. The same holds
for $30x$ whenever $x$ has prefix $w_P$.
\end{enumerate}
\end{lemma}
\begin{proof}
Apply Xi's observation of Section~\ref{sub:weight}
to each of $\{0,1,3\}$ and $\{1,2,3\}$. This gives
(1) for $i=1$. For $i=2$ use $c_{23}=1/\sqrt{2}$,
$c_{03}\ge1/\sqrt{2}$. The prefixes $32$ and $30$
exclude descent $0$ and $2$, respectively, by the
last test of that section. For $232$ the third
inversion is $\alpha_2+\sqrt{2}\alpha_3$, with
inner product at most $-1$ with $\alpha_0$.
The second inversions for $23$ and $03$ have inner
product $1-2c_{23}^2-2c_{03}^2\le-1$.
This proves (1).

If $k\in K$ is a left descent in (2), then $ky$
begins with $3k$, by the longest dihedral prefix.
For $k=1$ both other letters in $K$ are excluded by
Xi's observation. For $k=0,2$ this excludes $1$,
and the only possible next letter in $K$ is the
other of $0,2$. It too is excluded when $i=2$.
If both occur, they commute, so neither can occur
next. Stripping the second still gives a prefix $30$
or $32$, since $3$ was retained as a descent after
the first step. Hence $1$ is still excluded.

For (3) write $x=v$ or $x=w_P\cdot d$. In either
case $0$ is not a descent of $x$ and $x$ cannot
begin with $30$. This follows from support for $v$,
and from (1) applied to $x$ and $3x$ in the second
case, since $3x$ then begins with $i3i$.
Consequently $0x$ cannot have descent $3$, and
$30x$ cannot have descent $0$. Either would force
$x$ to begin with $30$ as $m_{03}\ge4$. The prefix
$30$ excludes $1$. It excludes $2$ as well if $i=2$.
If $i=1$, a descent $2$ of $30x$ would persist on
stripping $3$ and $0$, whereas $x$ has no such
descent by support or (1).
\end{proof}

For later use we spell out the degree consequences.
If $y$ begins with $3$, then
\begin{equation}\label{eq:fourdegree}
 \deg(mT_y)\le a,\qquad
 \deg(mT_y)\le0\quad\text{if also }0\in\mathcal L(y)
                   \text{ and }(b>a\text{ or }i=2).
\end{equation}
Indeed $mT_0$ has degree at most zero and is just
$-B^{-1}m$ for $b>a$. Apply part~(2) and use
$mT_2=A m$. The first bound also holds if $y$ begins
with $03$. After stripping $0$ the only possible
nonempty $K$-prefix is then $1$ or $2$, and the
simple products in Lemma~3.15 of~\cite{SeriesV} cost at
most $a$ on $m$ and on $m_5$ when it occurs in $mT_0$.

\begin{proof}[Proof of Theorem~\ref{th:four}]
For $x$ with prefix $w_P$ one has $3\in\mathcal L(x)$.
Lemma~\ref{lem:fourprefix}(3) gives length additivity of $u p x$.
Form the vector
\[
       h=\widehat C_{u p w_P}\in N,\qquad
       R_i=\sum_{l=0}^3 A^{l-3} T_{[3,i]_l}.
\]
With $[3,i]_0$ empty, $C_{w_P}=C_{(i)}R_i$.
We claim
\begin{equation}\label{eq:smallh}
           h=m T_{30} C_{w_P}+\eta R_i ,
\end{equation}
where
\[
  \eta=(B^{-1}-B/A^2)m+A^{-1}m C_{(0)}C_{(i)}-g_i ,
\]
with $g_i=m_5$ if $i=2$ and $b\le a$, and $g_i=0$ otherwise.
Indeed, for a basis vector $m_l$ with descent $i$ the
vector $m_l R_i$ is bar fixed, since its multiple by
$A+A^{-1}$ is $m_l C_{w_P}$. Expand the bar-fixed vector
$m C_{(3)} C_{(0)} C_{w_P}$. Its difference from
$m T_{30} C_{w_P}$ is
\[
   \big((A^2+1)B^{-1}m+A^{-1}m C_{(0)}C_{(i)}\big)R_i .
\]
Subtracting $(Fm+g_i)R_i$ gives the claimed expression.
For the correction in~\eqref{eq:smallh} use
$m C_{(0)}=m_5$ when $b\le a$ and $m C_{(0)}=0$ otherwise.
For $b>a$ the correction is simply
$(B^{-1}-B/A^2)m$ for either value of $i$.
For $b\le a$ and $i=2$ the action of $T_2$ on $m_5$
gives $\eta=(B^{-1}-B/A^2)m+A^{-2}m_5$.
For $i=1$ the action of $C_{(1)}$ on $m_5$ gives
\[
 \eta=A^{-1}m_3+2B^{-1}m\quad (b<a),\qquad
 \eta=A^{-1}(m_3+m+m_6)\quad (b=a).
\]
In all cases $b<2a$ makes every nonzero coordinate strictly
negative in degree and every index in the support has
right descent $i$.
Every $30v$ with $v\in W_P$ is a shortest representative by
Lemma~\ref{lem:fourprefix}(3). The same holds for the
words $[3,i]_l$ in $R_i$ by their support and their
proper dihedral lengths. Thus the resulting bar-fixed
vector has just the required leading coordinate modulo
strictly negative degrees. This proves~\eqref{eq:smallh}.

We now multiply $h$ by $T_d$ for an arbitrary shortest
representative $d$ of $W_P d$. Write $v\in W_P$ and
$x=v d$. Then $x=v\cdot d$ has precisely $v$ as its
parabolic prefix on $P$.

\smallskip
\noindent\emph{The term with $\eta$.}
Every term of $\eta R_i T_d$ has strictly negative degree.
For $l=2,3$ the word $[3,i]_l d$ is shortest modulo
$W_K$ by Lemma~\ref{lem:fourprefix}(1), since $i$ is
not a left descent. For $l=1$ use part~(2) of that lemma.
Each possible prefix costs at most $a$ on $m,m_3,m_6$
when present. In the case $02$ use $m_3 T_0=B m_3$
and $\deg(m_3T_2)=0$, or the symmetry at $b=a$ for
$m_6$. The term in $m_5$ occurs only for $i=2$,
$b\le a$, so again the cost is at most $a$.
There is a factor $A^{-2}$.

For $l=0$, let $k$ be the
parabolic prefix of $d$ on $K$. We have $i\notin\mathcal L(k)$. Every basis vector occurring in $\eta$ has descent
$i$, so
\[
              m_l T_k=A^{-1}m_l T_{ik}
\]
for each such basis vector, since $ik=i\cdot k$. The bounds of
Lemma~3.15 of~\cite{SeriesV} and its proof give degree at
most $3a$ on the left for $m,m_3,m_6$ whenever they
occur. The factor $A^{-3}$ and the negative coefficients
in degree suffice. For the summand $A^{-2}m_5$ use
$m_5=m C_{(0)}$ when $b\le a$. The quadratic relation
and~(3.10) of~\cite{SeriesV} give
$\deg(m_5 T_y)\le\rho+b$ for all $y\in W_K$.
Since $i=2$ is a descent of $m_5$ and an ascent of $k$,
we get $\deg(m_5 T_k)\le\rho+b-a$. Thus this contribution
has degree at most $\rho+b-6a\le-a$, even at $b=a$.

\smallskip
\noindent\emph{The first term.}
We have to bound
\begin{equation}\label{eq:smallv}
           A^{\ell(v)-4}m T_3 T_0 T_x .
\end{equation}
Put $U_x=m T_3 T_0 T_x$. We give the bounds before
multiplying by $A^{\ell(v)-4}$. We use the following
simple consequences of the dihedral prefix rule.
If $0\notin\mathcal L(x)$ and $3\in\mathcal L(0x)$,
then $x$ begins with $303$. In that case
\[
       U_x=mT_{30x}+(A-A^{-1})mT_{0x},
\]
where $30x$ begins with $03$. Otherwise, when both
steps increase length, $U_x=mT_{30x}$ and $30x$
begins with $3$. In this latter case a descent $0$
of $30x$ requires $x$ to begin with $30$.

\begin{itemize}
\item For $v=w_P$ Lemma~\ref{lem:fourprefix}(3)
gives the desired leading vector.
For $v=i3i,3i3$ one has $0\notin\mathcal L(x)$
by part~(1). The prefix $303$ is impossible. Indeed
for $v=i3i$ the letter $3$ is not a descent, and
for $v=3i3$ the element $3x$ already begins with $i3$,
excluding $03$. Thus $U_x=mT_{30x}$. For $i=1$
neither $0$ nor $2$ is a descent of $30x$. In fact
$x$ cannot start with $30$ since, for $v=313$, the
prefix $13$ of $3x$ excludes $0$ by Xi's observation.
A descent $2$ would persist in $x$, also impossible.
For $i=2$ the prefix $30$ excludes $2$. Only $0$ is
possible. In either case $\deg U_x\le0$.

\item For $v=3i$ again $0\notin\mathcal L(x)$.
If $3\notin\mathcal L(0x)$ then $\deg U_x\le a$
by~\eqref{eq:fourdegree}. Otherwise $x$ begins with
$303$, so $i=2$, as $03$ excludes descent $1$ of $3x$.
Since $0x$ has both descents $0,3$,
\eqref{eq:fourdegree} gives $\deg(mT_{0x})\le0$.
Also $\deg(mT_{30x})\le a$, giving the same bound.

\item For $v=i3$ the letter $3$ is not a descent
of $x$. If $0$ is not a descent either, the cost is at
most $a$. A descent $0$ requires $i=2$, by Xi's
observation. In that case $0x$ cannot begin with $3$,
by the exclusion of simultaneous prefixes $i3$ and $03$.
Thus
\[
             U_x=mT_{30x}+(B-B^{-1})mT_{3x}.
\]
The first term has degree at most $a$. The element $3x$
begins with $3i$ and cannot have descent $i$, since
otherwise $x$ would begin with $i3i$, excluding its
descent $0$. Thus $3x$ is shortest on the left and
$\deg U_x\le\max(a,b)<2a$.

\item For $v=3$, if $0$ is not a descent of $x$ the
first two formulas for $U_x$ and~\eqref{eq:fourdegree}
give degree at most $2a$. If it is, $x$ starts with
the longest word on $\{0,3\}$. Write $a'=A-A^{-1}$
and $b'=B-B^{-1}$. Then
\[
      U_x=mT_{30x}+a'mT_{0x}+b'mT_{3x}+a'b'mT_x .
\]
Both $30x$ and $3x$ begin with $03$ and $0x$ begins
with $3$. The first three degrees are at most
$a,2a,b+a$. For the last term the bound is $2a+b$
if $b\le a$, and $a+b$ if $b>a$, by~\eqref{eq:fourdegree}.
This is strictly below $3a$ except possibly at $b=a$.

\item Finally $v=i$ or $v=\varnothing$. Now $3$ is
not a descent of $x$. If $0$ is not a descent the
degree is at most $a$. If it is, expand
\[
             U_x=mT_3T_{0x}+(B-B^{-1})mT_{3x}.
\]
The second term has degree at most $b+a<3a$. The
first has degree at most $a$ unless $x=0\cdot3\cdot y$.
In that case it equals
\[
                  mT_y+(A-A^{-1})mT_{0x}.
\]
The latter summand has degree at most $2a$. If $v=i$,
then $0x$ retains descent $i$ and hence has prefix
$w_P$. So $y$ begins with $i3i$ and its $K$-prefix
is just $i$, by part~(1) applied after stripping $i$.
This gives degree $a$ for $mT_y$.
If $v=\varnothing$, the bound is $\rho$, with
factor $A^{-4}$ in~\eqref{eq:smallv}.
\end{itemize}

\smallskip
\noindent\emph{The two sides of the wall.}
When $b\ne a$ every estimate for a lower term was strict.
As $h$ is a right eigenvector for $T_i,T_3$ with eigenvalue
$A$ by~\eqref{eq:smallh}, there is a right module map
\[
             C_{w_P}\HH_L\longrightarrow N,\qquad
                        C_{w_P}T_d\longmapsto h T_d .
\]
Indeed the source is induced from the line on which the
two generators act by $A$. The map commutes with bar.
The strict estimates show that the image of $C_{w_Pd}$
is $\widehat C_{u p w_P d}$. To see this, apply
\eqref{eq:induce} on the right to replace $C_{w_P}T_d$
by $C_{w_Pd}$. Every correction has negative degree and
multiplies a vector of degree at most zero. The bar-fixed
image is then determined by its leading coordinate.
Hence the canonical vectors indexed by $\mathcal U$
span a right submodule in the induced cell section.
The section is a quotient of two right lower sets.
A path leaving it cannot return, so $\mathcal U$ is a
union of ambient right cells.

\smallskip
\noindent\emph{On the wall.}
At $b=a$ take $d=03u$. This is reduced and shortest in
$W_Pd$. In fact $3u$ has only left descent $3$, since
a second descent would force a second $3$ in an expression
for $3u$ starting with $3$, whereas $u\in W_K$.
The element $03u$ cannot have descent $3$, as this
would require $3u$ to begin with $303$. Its only descent
is $0$ by stripping this letter. Moreover for $v=3$
the element $x=303u$ cannot have descent $0$. Otherwise
$u$ would begin with $0$, whereas its two descents $1,2$
and $\ell(u)=6<\ell(w_K)$ exclude this.

In~\eqref{eq:smallv} the only lower contribution of
degree zero is now $[v^{4a}](mT_u)=m_6$ at
$v=\varnothing$. Thus $hT_d$ has coefficient with
constant term one at $\widehat C_{w_J x_6}$, also in
canonical coordinates by~\eqref{eq:induce}. This gives
\[
          u\sim_R w_J x_6\leq_R u p w_P\leq_R u .
\]
The first equivalence holds in the parabolic, the middle
comparison lifts from the induced section, and the last
uses the reduced prefix.

Finally, under the conjugacy assumptions, every incident
chamber of any proposed finite arrangement contains a
point with $0<b<2a$ and $b\ne a$. Indeed after an
integral realization of the wall signs one can perturb
inside the chamber and avoid the proper hyperplane
$b=a$. Part~{\rm(a)} then makes $\mathcal U$ invariant
under every chamber right relation. The zero parabolic
is trivial. Since $u\notin\mathcal U$ and $u p w_P\in
\mathcal U$, this proves the failure of right generation.
Inversion gives the left assertion.
\end{proof}

\begin{example}\label{ex:joinrest}
In Theorem~\ref{th:four} suppose the conjugacy
conditions there hold, and allow any of the additional
simple classes to have weight zero. The same failure
at $b=a>0$ persists. In fact every injective refinement
restricts to $0<b<2a$ with $b\ne a$ on the four
letters, with the two parameter classes specified in that theorem still distinct. The first assertion of
Proposition~4.6 of~\cite{SeriesVI} projects any proposed
chain to the four generators. Each right chamber step projects
to an equivalence for the restricted refinement, and each zero
translation projects to the identity since none of the four
weights vanishes. On the four generators $\mathcal U$ is
invariant under these restricted moves by Theorem~\ref{th:four}.
This proves the separation even if a simple conjugacy class
splits inside the four-generator parabolic.
\end{example}

\begin{example}[Finite bonds in every higher rank]\label{ex:ixallranks}
For each $n>4$, start with Example~\ref{ex:leastfour}, attach a path of $n-4$ new nodes to node~$0$, label each new path edge $4$, and give every remaining new pair exponent $2$. The result is connected and all bonds are finite. Since even edges do not join simple conjugacy classes, $0$ remains nonconjugate to $1,2,3$. At the constant weight one, Theorem~\ref{th:four} therefore gives failure on both one-sided relations in the enlarged system. The separating subset is invariant under every right-cell
move in an incident chamber, including moves through
elements involving the new generators.
\end{example}

\newpage
\section{Sharpness and a preorder obstruction}\label{sec:limits}

\subsection{The classification in Coxeter rank at most three}
\label{sub:class3}

\begin{corollary}\label{cor:rankthree}
With one independent variable per simple conjugacy class, for $|S|\le3$ there is always a finite complete arrangement
with constant partitions on facets, refinement, the two-sided
join and the integral filtrations of Theorem~6.3 of~\cite{SeriesIV}.
Conjecture~A fails exactly for the rank-three systems
whose multiset of exponents is given by
\begin{equation}\label{eq:classification}
 \{r,2r,h\},\qquad r\ge3\text{ odd},\qquad
 h\in\{2,4,6,\ldots\}\cup\{\infty\},\qquad
                 (r,h)\ne(3,2).
\end{equation}
In all other cases both A and B hold. In the exceptional
systems the failure is one-sided, on the axis where the
class disjoint from the odd edge has weight zero.
\end{corollary}
\begin{proof}
Finite type is covered in Section~\ref{sub:affinput}.
In infinite dihedral type use the explicit infinite dihedral cells in \cite[\S5.B]{BonSemi}.
In affine Coxeter rank three the groups are
$\widetilde A_2,\widetilde C_2,\widetilde G_2$.
The first has a single parameter class. In the other
two cases apply \cite[\S6]{ZAffine} with the partition
theorems of \cite{Guilhot} and the properties of
\cite{GPC,GPG}. In particular the diagram with exponents
$2,3,6$ satisfies A. Products follow componentwise for the partitions
and joins, and Theorem~6.3 of~\cite{SeriesIV} applies to every incidence.

For infinite irreducible nonaffine groups satisfying
(5.1) of~\cite{SeriesVI}, apply Theorem~6.1 of~\cite{SeriesVI}, recalled in Section~\ref{sub:prior}.
With only three generators, (6.1) of~\cite{SeriesVI} forces
$s=p$ or $s=q$ and the pair $p,q$ itself must have odd
exponent $k$, since an odd path cannot go through a zero
node. The remaining exponent must be even or infinite.
Conversely these data give the configuration. The only
remaining diagrams have one commuting pair and two other
finite exponents. Theorem~8.1 of~\cite{SeriesVI} gives precisely
the cases with $h=2$ in~\eqref{eq:classification}.
\end{proof}

\begin{example}\label{ex:rankthree}
Set the weight of the node off the odd edge to zero
and keep the other weight positive. The one-sided
join holds in affine type $\widetilde G_2$ with exponents
$2,3,6$, but fails for $2,5,10$, $3,4,6$ and $3,6,\infty$.
Replacing six by eight in the last triple restores
generation. Indeed halving eight gives four, so the
equality with the odd exponent in~(6.1) of~\cite{SeriesVI}
is essential.
\end{example}

\subsection{The obstruction for a single one-sided preorder}\label{sub:preB}

For right $X$-cells, let the saturated preorder be the transitive closure of comparisons witnessed by a pair of representatives, with free changes of representative within an $X$-cell. Write
$\preceq^R_{Y|X}$, using $\le_R^Y$ in place of $\le_{LR}^Y$.
Even when all the parameters are positive the
one-sided analogue of the first inclusion in
\cite[Theorem~6.1, equation~(6.1)]{SeriesIV} can fail.
The cited statement is for two-sided comparisons.
In particular the extra freedom to change representatives
does not guarantee recovery from a specified
incident chamber.

\begin{proposition}\label{prop:preB}
Suppose $0,1,2$ generate a standard parabolic of type
$B_3$ as in~\eqref{eq:fourdiagram}. Take strictly positive
weights $X,Y$ with $X(0)=X(1)=X(2)$ and
$Y(0)=b$, $Y(1)=Y(2)=a$. Write $[w]$ for the right
$X$-cell of $w$. Then
\begin{align*}
       121&\le_R^X 1021,\\
       [121]&\not\preceq^R_{Y|X}[1021]
                         &&(a<b<2a),\\
       121&\le_R^Y 1021 &&(0<b<a).
\end{align*}
The failure thus occurs for a weak specialization and
depends on the refining direction. The least possible
rank for such a failure at strictly positive weights
under weak specialization is three.
\end{proposition}
\begin{proof}
In~\eqref{eq:covercoef} use $w=1021$, $y=121$, $s=2$.
The deleted letter is $0$. The coefficient is one
at $X$, and $v^{a-b}+v^{b-a}$ at $Y$ for $b<a$.
To exclude all paths in the other case it suffices to
work inside $B_3$. Indeed parabolic prefix projection
preserves the right preorders at both weights by
Section~\ref{sub:parind}. It therefore takes any
proposed path to one inside this parabolic.

Normalize the common $X$-weight to one. The $X$-values
of $1021$ and $121$ are $2,3$. For the former, the
length-additive steps from $02$ to $102$ to $1021$
have returns by~\eqref{eq:covercoef}, using left
multiplication by $2$ and then right multiplication
by $2$, respectively. Apply P12 to $02$ and $121$.
For $a<b<2a$, both $Y$ and $(X,Y)$ lie in the same
open interval of the type-$B_3$ partition. Each index
uses a fixed form there by \cite[Lemma~5.23]{SeriesVII},
with its two weight symbols interchanged.
Projecting $(X,Y)$ to $X$ by Theorem~2.8 of~\cite{SeriesIII}
groups the forms $pa+qb$ in \cite[Lemma~5.23]{SeriesVII}
by their common evaluation at the wall. Explicitly the forms are
\[
 0,\ a,\ b,\ a+b,\ 3a,\ 2a+2b,\ 6a+3b,\ 2b-a,\ 5a-b,\ a+3b.
\]
Their grouping uses $p+q$, obtained by evaluating the
middle interval formulas in \cite[\S2.11, (2.12)]{SeriesVII} at the
common weight.
The $Y$-value is $a+b$ on
$X$-value two and $3a$ on $X$-value three. Values
on the lower and higher $X$-levels are bounded above by
$2b-a$ and below by $5a-b$, respectively. Since
\[
                  2b-a<a+b<3a<5a-b,
\]
a descending $Y$-step starting on level two or three
cannot decrease the $X$-value, and a step from a higher
level cannot return to either. Changes of representative
preserve the $X$-value. Thus a path between the prescribed
endpoints must stay on these two levels in weakly
increasing order of $X$-value. At values $2$ and $3$ a
$Y$-comparison preserving the $X$-value preserves the
$Y$-value and hence is a $Y$-equivalence. It is an
$X$-equivalence by refinement. Thus a path would require
one $Y$-comparison from a member of $[1021]$ to a
member of $[121]$.

Take parabolic prefixes on $K=\{0,1\}$. Every member
of $[1021]$ begins with $1$ by invariance of left descents.
We claim that $10$ must also be a prefix.
Indeed if its $K$-prefix were just $1$, the possibilities
would be
\[
                  1,\ 12,\ 121,\ 1210,\ 12101,\ 121012
\]
by the six shortest representatives inside $W_{\{0,1,2\}}$ modulo $W_K$ on the left.
The first two have value one and the rest have value
at least three. Every member of $[121]$
has $K$-prefix exactly $1$. It must begin with $121$
by its left descents. Use the eight suffixes in the
proof of Lemma~3.15 of~\cite{SeriesV}. The four starting
with $010$ give the prefix $121010=120101$ of value
at least four, by the factor $0101$. In the other four
cases deleting the initial $1$ leaves $21,210,2101$
or $21012$, none with descent $0$. This proves the
assertion about the $K$-prefix.

At $Y$ the prefixes in the first cell have value at
least $b$ within $W_K$, while those in the second
have value $a$. Monotonicity on this parabolic
contradicts the required comparison. For the two
refining directions one can take the lexicographic
weights with first coordinate $X$ and second coordinate
larger or smaller at $0$ than at $1,2$ in $B_3$.

Finally at strictly positive weights in rank two a
descending right comparison preserves every left
descent. Apart from the identity and the possible
longest element, words with a common first letter
are totally ordered by extension of their alternating
expressions. Any descending comparison is therefore
an extension or an equivalence, since a step to a
shorter word in that chain has a return. Extensions
are available at every weight, and equivalences at
$X$ are available by definition. The rank-one case
is immediate.
\end{proof}

\subsection{Two-sided generation at the positive counterexample}
\label{sub:ixtwosided}

\begin{corollary}\label{cor:ixpositive}
Take the four-generator system in Example~\ref{ex:leastfour}.
It satisfies P1--P15 at every positive integral weight.
At equal positive weights its two-sided cells are exactly the
levels of $\ba$. Each of them is generated by the two-sided
cells of the two incident chambers. Thus P1--P15, even together
with this two-sided equality, do not imply one-sided generation.
\end{corollary}

\begin{proof}
The maximal spherical subsets are $012,023,13$, where strings
in this list denote sets. The first two have type $B_3$, the
last has type $I_2(4)$, and the other two triples have complete
infinite diagrams. Thus every spherical triple is
irreducible, as in \cite[Example~3.21]{SeriesVII}.
By \cite[Theorem~3.20]{SeriesVII} this gives the asserted
properties at positive integral weights. At all nonnegative
ordered weights we have refinement and $\ba_L=m_L$.

Normalize the common wall weight $X$ to one. Write $Y_-,Y_+$
for the ordered weights with $a=(1,0)$ and $b=(1,-1),(1,1)$,
respectively, in lexicographic order. Any finite complete
arrangement with constant partitions must include $b=a$.
Otherwise Theorem~\ref{th:four} would give different right
partitions inside one chamber. All other hyperplanes through
the origin miss the positive point under consideration.
Thus $Y_-,Y_+$ represent the two incident chambers.
Let $\approx$ denote the join of their two-sided relations.
Refinement makes $\ba_X$ constant along $\approx$.
For any $w$, choose a spherical factor $d$ attaining its value
at $Y_+$. Length additivity gives $w\le_{LR}^{Y_+}d$. Equality
of values gives $w\sim_{LR}^{Y_+}d$. We need only connect the
spherical indices at each common wall value.

Write $e$ for the identity and $w_{012}=w_{\{0,1,2\}}$, and similarly for the other triples. On $012$ each of the levels $0,1,2,3,4,9$ forms one two-sided
wall cell, with representatives
\[
 e,\quad 0,\quad 02,\quad 121,\quad 0101,\quad w_{012}.
\]
For a short verification join $x$ to $xs$ when $\ell(xs)>\ell(x)$
and $\mathcal R(x)\setminus\mathcal R(xs)\ne\varnothing$,
and include the inverse edges. Each edge is a two-sided
equivalence by~\eqref{eq:covercoef}. The six displayed words
have distinct values by parabolic restriction. Their components
exhaust the group. Indeed, with the signed permutations in
Section~\ref{sub:ixrow}, take right descents at a negative first
entry and at each inverted adjacent pair. Starting at $0,02,121,0101$
the numbers of new elements at successive distances, including
the starting point, are $(1,2,5,4,2)$, $(1,2,3,2,1)$,
$(1,2,3,2,1)$ and $(1,2,3,4,4)$. For example from $0$ the first
step reaches $01,10$. To obtain each next set, take the three
right extensions and the inverses of the three right extensions
of the inverse of each current word, testing the shorter endpoint
against the longer as above, and remove the sets already met.
The four sizes and the two singletons add to $48$.
Interchange $1,3$ for the triple $023$. The two variables
restrict independently on each triple, so finite type $B$
generation \cite[Theorem~4.9]{ZS} joins each of these cells
inside $\approx$ by parabolic induction.

The values $0,1,2$ have common representatives in the two triples.
The value $3$ is represented by $121$ and $323$.
These are equivalent at both perturbations in the complete
parabolic $123$ by the complete graph formula.
For value $4$, the words $0101,0303$ belong to one two-sided
cell in the complete parabolic $013$ at each perturbation,
since both have value $2a+2b$. To connect $1313$ as well use
\[
                  z=3131010 .
\]
The two end braids give $1313010$ and $3130101$. These three
expressions are closed under braids and have no cancellation.
Thus $z$ is reduced and contains both $3131=1313$ and
$1010=0101$. Its value in this complete parabolic is
$\max(4a,2a+2b)$, the largest weight of a finite longest
factor. The two attaining factors switch as $b$ passes $a$,
giving $1313\sim_{LR}^{Y_-}z\sim_{LR}^{Y_+}0101$.
The remaining nonidentity elements in $W_{\{1,3\}}$ have
value one and are joined to a simple reflection at both
weights. Finally $w_{012},w_{023}$ have common maximal
spherical weight $3b+6a$ at each perturbation. They lie
in one lowest two-sided cell by \cite[Theorem~5.7]{SeriesII}.
This completes the connection of every level.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:ixmain}]
Corollary~\ref{cor:rankthree} gives the list and excludes
positive failures in smaller rank. Theorem~\ref{th:four}
and Example~\ref{ex:leastfour} give the two separated words.
Corollary~\ref{cor:ixpositive} gives the assertions about
Lusztig's properties and two-sided generation.
\end{proof}


\begin{thebibliography}{99}
\raggedright
\bibitem{KL}
D.~Kazhdan and G.~Lusztig, Representations of Coxeter groups and Hecke algebras, \href{https://doi.org/10.1007/BF01390031}{Invent. Math.} 53 (1979), 165--184.

\bibitem{LusztigBook}
G.~Lusztig, Hecke Algebras with Unequal Parameters, CRM Monograph Series 18, American Mathematical Society, 2003. Revised edition (2014), \arxiv{math/0208154v2}.

\bibitem{MZ}
E.~Marberg and Y.~Zhang, Gelfand $W$-graphs for classical Weyl groups,
\href{https://doi.org/10.1016/j.jalgebra.2022.06.023}{J.~Algebra} 609 (2022), 292--336, \arxiv{2012.13868v2}.

\bibitem{BonSemi}
C.~Bonnaf\'e, Semicontinuity properties of Kazhdan--Lusztig cells, New Zealand J.~Math. 39 (2009), 171--192, \arxiv{0808.3522v2}.

\bibitem{BGasym}
C.~Bonnaf\'e and J.~Guilhot, Asymptotic lowest two-sided cell, \arxiv{1103.4025v2} (2011).

\bibitem{Guilhot}
J.~Guilhot, Kazhdan--Lusztig cells in affine Weyl groups of rank~2, \href{https://doi.org/10.1093/imrn/rnp243}{Int. Math. Res. Not. IMRN} (2010), 3422--3462, \arxiv{0901.1711v3}.

\bibitem{GPC}
J.~Guilhot and J.~Parkinson, Balanced representations, the asymptotic Plancherel formula, and Lusztig's conjectures for $\widetilde C_2$, \href{https://doi.org/10.5802/alco.75}{Algebr. Comb.} 2 (2019), 969--1031, \arxiv{1803.11067v2}.

\bibitem{GPG}
J.~Guilhot and J.~Parkinson, A proof of Lusztig's conjectures for affine type $G_2$ with arbitrary parameters, \href{https://doi.org/10.1112/plms.12211}{Proc. Lond. Math. Soc.} (3) 118 (2019), 1188--1244, \arxiv{1711.06551v5}.

\bibitem{BI}
C.~Bonnaf\'e and L.~Iancu, Left cells in type $B_n$ with unequal parameters, \href{https://doi.org/10.1090/s1088-4165-03-00188-2}{Represent. Theory} 7 (2003), 587--609, \arxiv{math/0302037v1}.

\bibitem{BGIL}
C.~Bonnaf\'e, M.~Geck, L.~Iancu and T.~Lam, On domino insertion and Kazhdan--Lusztig cells in type $B_n$, in Representation Theory of Algebraic Groups and Quantum Groups, \href{https://doi.org/10.1007/978-0-8176-4697-4_3}{Progr. Math. 284}, Birkh\"auser, 2010, 33--54.

\bibitem{ZS}
Y.~Zhang, Integral and Hecke-algebra semicontinuity of Kazhdan--Lusztig cells in type $B$, preprint, \hexa{2612.03882v2} (2026).

\bibitem{ZFinite}
Y.~Zhang, Integral cellular bases and wall filtrations for finite Coxeter groups, \hexa{2612.08370v1} (2026).

\bibitem{BonDyer}
C.~Bonnaf\'e and M.~Dyer, Semidirect product decomposition of Coxeter groups, \href{https://doi.org/10.1080/00927870902980354}{Comm. Algebra} 38 (2010), 1549--1574, \arxiv{0805.4100v3}.

\bibitem{XiComplete}
N.~Xi, Lusztig's $a$-function for Coxeter groups with complete graphs, \href{https://www.math.sinica.edu.tw/bulletins/20121/2012103.pdf}{Bull. Inst. Math. Acad. Sin. (N.S.)} 7 (2012), 71--90.

\bibitem{XieComplete}
X.~Xie, Conjectures P1--P15 for Coxeter groups with complete graph, \href{https://doi.org/10.1016/j.aim.2021.107565}{Adv. Math.} 379 (2021), 107565, \arxiv{1903.00078v2}.

\bibitem{GaoXie}
J.~Gao and X.~Xie, Conjectures P1--P15 for hyperbolic Coxeter groups of rank 3,
\href{https://doi.org/10.1016/j.jalgebra.2020.09.020}{J. Algebra} 567 (2021), 139--195, \arxiv{1906.09451v2}.

\bibitem{SeriesVI}
Y.~Zhang, Lusztig's conjectures and cells in two-dimensional Coxeter groups, Paper~VI in this series, revised manuscript (2026).

\bibitem{GeckInd}
M.~Geck, On the induction of Kazhdan--Lusztig cells, \href{https://doi.org/10.1112/S0024609303002236}{Bull. London Math. Soc.} 35 (2003), 608--614.

\bibitem{GeckRelative}
M.~Geck, Relative Kazhdan--Lusztig cells, \href{https://doi.org/10.1090/S1088-4165-06-00287-1}{Represent. Theory} 10 (2006), 481--524, \arxiv{math/0504216v2}.

\bibitem{SeriesV}
Y.~Zhang, Parabolic reduction and diagonal degree tests for Lusztig's conjectures, Paper~V in this series, revised manuscript (2026).

\bibitem{SeriesII}
Y.~Zhang, Degree detection and the lowest cells of~Coxeter~groups, Paper~II in this series, revised manuscript (2026).

\bibitem{SeriesIII}
Y.~Zhang, Semicontinuity of Kazhdan--Lusztig cells for finite-rank Coxeter systems under four of Lusztig's properties, Paper~III in this series, revised manuscript (2026).

\bibitem{SeriesIV}
Y.~Zhang, Integral cell modules over parameter cones, Paper~IV in this series, revised manuscript (2026).

\bibitem{SeriesVII}
Y.~Zhang, Lusztig's conjectures for Coxeter groups of spherical rank three, Paper~VII in this series, revised manuscript (2026).

\bibitem{BjBr}
A.~Bj\"orner and F.~Brenti, \href{https://doi.org/10.1007/3-540-27596-7}{Combinatorics of Coxeter Groups}, Graduate Texts in Mathematics 231, Springer, 2005.

\bibitem{Humphreys}
J.~E.~Humphreys, \href{https://doi.org/10.1017/CBO9780511623646}{Reflection Groups and Coxeter Groups}, Cambridge Studies in Advanced Mathematics 29, Cambridge University Press, 1990.

\bibitem{HL}
C.~Hohlweg and J.-P.~Labb\'e, On inversion sets and the weak order in Coxeter groups, \href{https://doi.org/10.1016/j.ejc.2016.01.002}{European J. Combin.} 55 (2016), 1--19, \arxiv{1502.06926v3}.

\bibitem{HLR}
C.~Hohlweg, J.-P.~Labb\'e and V.~Ripoll, Asymptotical behaviour of roots of infinite Coxeter groups, \href{https://doi.org/10.4153/CJM-2013-024-6}{Canad. J. Math.} 66 (2014), 323--353, \arxiv{1112.5415v3}.

\bibitem{ZAffine}
Y.~Zhang, Affine cellular filtrations and sharp parameter walls, \hexa{2612.08371v1} (2026).

\bibitem{CHbound}
X.~Chen and H.~Hu, Boundedness of Lusztig's $\mathbf a$-function
for Coxeter groups of finite rank,
\href{https://doi.org/10.1007/s00222-026-01453-1}{Invent. Math.} (2026),
\arxiv{2503.06432v10}.

\bibitem{EW}
B.~Elias and G.~Williamson, The Hodge theory of Soergel bimodules, \href{https://doi.org/10.4007/annals.2014.180.3.6}{Ann. of Math.} (2) 180 (2014), 1089--1136.

\bibitem{Giso}
M.~Geck, On Iwahori--Hecke algebras with unequal parameters and Lusztig's isomorphism theorem, \href{https://doi.org/10.4310/PAMQ.2011.v7.n3.a5}{Pure Appl. Math. Q.} 7 (2011), 587--620, \arxiv{0711.2522v4}.

\bibitem{TangP}
Q.~Tang, Lusztig's conjectures for $B_n$, $\widetilde B_n$, and $\widetilde C_n$, \hexa{2611.00205v3} (2026).

\bibitem{BonBook}
C.~Bonnaf\'e, \href{https://doi.org/10.1007/978-3-319-70736-5}{Kazhdan--Lusztig Cells with Unequal Parameters}, Algebra and Applications~24, Springer, Cham, 2017.
\end{thebibliography}
\end{document}